\documentclass[12pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=24mm,headheight=16pt,headsep=12pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,booktabs,microtype,xcolor,fancyhdr}
\usepackage[scaled=.90]{helvet}

\usepackage{hyperref}
\definecolor{navy}{HTML}{182E42}
\definecolor{sea}{HTML}{00645D}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
 pdftitle={Recovering a mixed Aleph expansion from scattered pairs},pdfauthor={Eli Katz},
 pdfsubject={Combinatorics on words, reconstruction and substitutions}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\newcommand{\ch}[1]{\section{#1}}
\newcommand{\page}[1]{\clearpage\section{#1}}
\newcommand{\lnk}[2]{\href{https://doi.org/#1}{#2}}
\title{\color{navy}\bfseries Recovering a mixed Aleph expansion\\from scattered pairs}
\author{Eli Katz}
\date{27 December 2026}
\begin{document}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\vspace*{-2.6em}
\begin{center}
{\color{navy}\LARGE\bfseries Recovering a mixed Aleph expansion\\[3pt]from scattered pairs\par}
\vspace{9pt}{\large Eli Katz}\quad{\small 27 December 2026}
\end{center}
\endgroup
\thispagestyle{plain}
\begin{abstract}
Two morphisms on seven letters model full and hidden spellings of Hebrew letter names. Starting at Aleph, choose one morphism for the whole word at each round. The letter counts determine exactly how many rounds of each kind occurred. We prove that the counts of ordered scattered pairs determine the entire history, even after identifying Tav with Vav. In fact, length fixes the weights for two further integer readings, one on letters and one on pairs. An exact decoder recovers the history from these three integers. For every $r\ge0$, two histories of $r+5$ rounds agree on all contiguous factor counts through length $2^r+1$. Erasing Mem gives a different obstruction, which we classify and repair with one bit. The recovery, separation and erasure results are formalised in Lean~4.
\end{abstract}
\ch{The reconstruction problem}
Let $A,L,P,M,D,T,V$ stand for Aleph, Lamed, Peh, Mem, Dalet, Tav and Vav. Identify final forms with their base letters. Fix these spellings throughout.
\[
\begin{array}{c@{\quad}ccccccc}
\toprule
 x&A&L&P&M&D&T&V\\\midrule
 H(x)&LP&MD&A&M&LT&AV&AV\\
 J(x)&ALP&LMD&PA&MM&DLT&TAV&VAV\\\bottomrule
\end{array}
\]
Extend both rows by concatenation. The full name $J(x)=xH(x)$ includes the parent. The hidden part $H(x)$ omits it. Write histories chronologically, with $W(\varepsilon)=A$ and $W(tg)=g(W(t))$. For example,
\[
 W(HJ)=LMDPA,\qquad W(JH)=LPMDA.
\]
Both have the same inventory. The first has one occurrence of $M$ before $P$, the second none. Does some such distinction always survive?
\begin{theorem}[Recovery]\label{main}
For any finite history $t$, the table
\[
 N_{xy}(w)=\#\{(p,q):1\le p<q\le |w|,\ w_p=x,\ w_q=y\}
\]
of $w=W(t)$ determines $t$. This remains true after merging $T,V$. More precisely, the triple $(|w|,I_c(w),U_{2,c}(w))$ defined in \S\ref{weights} suffices in either case. Its index $c$ is determined by $|w|$ alone.
\end{theorem}
The table includes $x=y$. It determines the positive length $n$ by $\sum N_{xy}=\binom n2$. For $n>1$ the sum of row $x$ and column $x$ is $(n-1)|w|_x$. The only output with $n=1$ is $A$. Thus the assertion about the triple implies the assertion about the table.

\page{Three integer readings}\label{weights}
Write $h,f$ for the numbers of $H,J$ in a history and $c=h+2f$ for its cost. Let $F_0=0,F_1=1$ denote the start of the Fibonacci sequence. We use the column maps
\[
 Q(a,b)=(b,a+b),\qquad P_*(x,y,z)=(z,x+z,y),\qquad e=(1,1,1).
\]
A weight on letters extends additively to a word. Put $p_i=P_*^i e$. Use the rows
\[
\begin{array}{c@{\quad}rrrrrrr}
\toprule
 & A& L& P& M& D& T& V\\\midrule
 E &0&0&0&1&-1&-1&-1\\
 \ell &1&1&1&0&2&2&2\\
 k &2&2&1&0&3&3&3\\
 q_0 &1&1&0&0&1&1&1\\
 q_1 &0&0&-1&0&-1&-1&-1\\
 d &0&1&0&0&1&1&1\\
 u &p_3&-p_1&-p_2&0&p_2&-e&-e\\\bottomrule
\end{array}
\]
For scalar weights put $[a,b](w)=\sum_{p<q}a(w_p)b(w_q)$. With $\sigma$ the sum of three coordinates and $\pi$ the first of two, define
\begin{align*}
 I_c(w)&=|\sigma(P_*^{2c}u(w))|,\qquad Z(w)=[\ell,k](w),\\
 S(w)&=([E,q_0](w),[E,q_1](w)),\qquad s_c(w)=\pi Q^c S(w),\\
 U_{\lambda,c}(w)&=\lambda s_c(w)+Z(w).
\end{align*}
For fixed $c$, $U_{\lambda,c}$ is a single signed weighted sum of entries of $N$. The weights depend on the length. All rows take identical values on $T,V$. We suppress $c$ when the word is an output of known cost.
\begin{lemma}[Inventory]\label{inventory}
On the orbit of $A$ we have
\[
 |w|=\ell(w)= F_{c+2},\qquad I_c(w)=\sigma(p_{3h+3}).
\]
Two histories have identical inventories if and only if both counts $h,f$ agree. This equivalence survives merging $T,V$, deleting $M$, or both. Each inventory has $\binom{h+f}{h}$ histories.
\end{lemma}
\begin{proof}
The incidence maps of $H,J$ are $B$ and $1+B$, so commute. On single letters $EH=E$, $EJ=2E$. Hence $E(w)=0$ and $\ell=1-E$ on letters gives $\ell(w)=|w|$. The pair $(\ell,k)$ starts at $(1,2)$ and transforms by $Q,Q^2$. Length therefore determines $c$ uniquely.
Direct substitution gives $uH=-P_*u$ and $uJ=(1-P_*)u$. Since $P_*^4(1-P_*)=-1$, applying $P_*^{2c}$ gives $(-1)^{h+f}p_{3h+3}$. The sum increases strictly along $p_i$, since each step adds the positive third coordinate. Thus $I_c$ determines $h$, then $f=(c-h)/2$. After deleting $M$ use $\ell$ to recover the original length. Both $\ell$ and $u$ vanish on $M$. Choosing the $h$ hidden positions proves the count.
\end{proof}

\page{The effect of a swap}
For a history $t$ write $s(t)=s_c(W(t))$, and use $Z(t)$ and $U_\lambda(t)$ in the same way. Let $a_{ij}$ and $d_{ij}$ denote the number of $A$'s and the value of $d$ on an output with counts $(i,j)$. By Lemma~\ref{inventory} the order is immaterial. Put
\[
 b_{ij}= F_{i+2j+1}d_{ij}.
\]
The following two rules are the reason for choosing the weights in \S\ref{weights}.
\begin{lemma}\label{moves}
Compare histories of equal counts and write $\Delta$ for their difference in the indicated statistic. Appending a common step acts by
\[
\begin{array}{c@{\qquad}cc}
\toprule
 &\Delta s&\Delta Z\\\midrule
 H&-\Delta s&-\Delta Z\\
 J&2\Delta s&\Delta Z\\\bottomrule
\end{array}
\]
If $t$ has counts $(i,j)$, the difference of $tJH$ minus $tHJ$ in $(s,Z)$ is $(b_{ij},a_{ij})$.
\end{lemma}
\begin{proof}
For a morphism $g$ we have the standard degree-two formula
\begin{equation}\label{lift}
 [v,z](g(w))=[vg,zg](w)+\sum_x |w|_x[v,z](g(x)),
\end{equation}
where $vg(x)=v(g(x))$. The two terms count positions in different image blocks and in the same block, respectively. See also \cite{lrr,rsw}. On taking differences at equal inventory the sum cancels.

If $\Delta S=(x,y)$, direct evaluation on the seven images gives
\[
 H:(x-y,-x),\qquad J:(4x-2y,2y-2x).
\]
Indeed $(q_0H,q_1H)=(q_0-q_1,-q_0)$, and $E$ scales by $1,2$. Multiplying these two column vectors by $Q,Q^2$, respectively, gives $-(x,y)$ and $2(x,y)$. These extra powers account for the change in cost. For $Z$, the form $\Delta[v,z]$ is alternating since the sum $[v,z]+[z,v]$ is determined by the inventory. Thus transformation of $(\ell,k)$ multiplies $\Delta Z$ by $\det Q=-1$ or $\det Q^2=1$.

Now compare $H(J(w))$ with $J(H(w))$. For each parent the two composite images have equal inventories, so the different-block terms in \eqref{lift} agree. The within-block differences are
\[
\begin{array}{c@{\qquad}rrrrrrr}
\toprule
 &A&L&P&M&D&T&V\\\midrule
 \Delta S_0&0&-1&0&0&-1&-1&-1\\
 \Delta S_1&0&1&0&0&1&1&1\\
 \Delta Z  &1&0&0&0&0&0&0\\\bottomrule
\end{array}
\]
Hence $\Delta S=d(w)(-1,1)$. Since $Q^3(-1,1)=(1,1)$, the cost $i+2j+3$ gives exactly $b_{ij}$. The last row gives $a_{ij}$.
\end{proof}

\page{A strict inequality between consecutive rows}
For $i,j\ge0$ define
\[
 r_{ij}=\sum_{l=0}^j 2^{j-l}b_{il},\qquad
 t_{ij}=\sum_{l=0}^j a_{il}.
\]
The sums record the effect of moving a hidden step across $j+1$ full steps. We need a strict comparison even when many earlier swaps have accumulated.
\begin{lemma}\label{gap}
For all $i,j\ge0$,
\[
 b_{i+1,j}-r_{ij}\ \ge\ t_{ij},\qquad b_{i+1,j}-r_{ij}>0.
\]
Also $b_{0,0}=0$, $a_{0,0}=1$ and $b_{0,j}>0$ for $j>0$.
\end{lemma}
\begin{proof}
For an arbitrary word $w$ set $a(w)=|w|_A$, write $\delta(z)=(z,z)$, and form
\begin{align*}
 B_j(w)&=Q^{2j}\delta(d(J^j(w))),&
 R_j(w)&=\sum_{l=0}^j2^{j-l}B_l(w),\\
 A_j(w)&=\sum_{l=0}^j a(J^l(w)),&
 X_j(w)&=Q B_j(H(w))-R_j(w).
\end{align*}
Each map is additive on words. For any such map $G$, $G(Jw)=G(w)+G(Hw)$, where $Jw$ abbreviates $J(w)$. Consequently
\begin{align*}
 B_{j+1}(w)&=Q^2(B_j(w)+B_j(Hw)),\\
 R_{j+1}(w)&=Q^2(R_j(w)+R_j(Hw))+2^{j+1}\delta(d(w)),\\
 X_{j+1}(w)&=Q^2(X_j(w)+X_j(Hw))-2^{j+1}\delta(d(w)),\\
 A_{j+1}(w)&=a(w)+A_j(w)+A_j(Hw).
\end{align*}
In the second line the extra term is the $l=0$ term of $R_{j+1}$. We claim coordinatewise that
\begin{equation}\label{xbound}
 X_j(w)\ \ge\ \big(A_j(w),\, A_j(w)+2^j d(w)\big).
\end{equation}
For $j=0$ use $d(Hw)-d(w)=a(w)+|w|_D$, read from the seven rules. For the induction put $A'=A_j(w)+A_j(Hw)$, $D'=2^j(d(w)+d(Hw))$ and $e'=2^{j+1}d(w)$. Then $A'\ge a(w)$ and $D'\ge e'$. Applying $Q^2$ in the third line gives the lower bound
\[
 (2A'+D'-e',\,3A'+2D'-e')\ \ge\
 (A'+a(w),\,A'+a(w)+e').
\]
This proves \eqref{xbound}. Take $w=H^i(A)$. Then $t_{ij}=A_j(w)$ and the difference on the left in the lemma is $\pi Q^i X_j(w)$. At $i=0$ the first coordinate is at least $a(A)=1$. For $i>0$, $d(w)\ge1$, and $\pi Q^i$ on a nonnegative vector is at least its second coordinate. Finally $J(A)$ contains $L$, which persists under $J$. This gives the last assertion.
\end{proof}

\page{Decoding the history}\label{dec}
Write $L_{hf}=H^hJ^f$ for the reference history. Subtract its reading to obtain the residual
\[
 z_\lambda(t)=U_\lambda(t)-U_\lambda(L_{hf}),\qquad
 D_\lambda(h,f)=
 \begin{cases}
 \lambda r_{h-1,f-1}+t_{h-1,f-1}& hf>0,\\
 0&hf=0.
 \end{cases}
\]
Moving the last $H$ of $L_{h+1,f}$ to the end gives $L_{hf}H$. Each swap contributes $(b_{h,l},a_{h,l})$ with $f-1-l$ subsequent full steps. Lemma~\ref{moves} gives total change $D_\lambda(h+1,f)$. Comparing an arbitrary predecessor $t$ with $L_{hf}$ therefore gives
\begin{equation}\label{recursive}
 z_\lambda(tH)=D_\lambda(h+1,f)-z_\lambda(t),\qquad
 z_\lambda(tJ)=z_{2\lambda}(t).
\end{equation}
\begin{proof}[Proof of Theorem~\ref{main}]
Work simultaneously for all integers $\lambda\ge2$. At counts $(i+1,j+1)$,
\begin{align}
 D_\lambda(i+1,j+1)&=D_{2\lambda}(i+1,j)+\lambda b_{ij}+a_{ij},\label{rect}\\
 \lambda b_{ij}+a_{ij}&>D_\lambda(i,j+1).\label{corner}
\end{align}
For $i=0$, \eqref{corner} follows from the last part of Lemma~\ref{gap}. Otherwise $b_{ij}-r_{i-1,j}$ is positive and at least $t_{i-1,j}$, so doubling it makes the inequality strict.

We prove $0\le z_\lambda(t)\le D_\lambda(h,f)$ by induction on $h+f$. On the axes there is only one history. In the interior, \eqref{recursive} puts the two endings in
\[
\begin{array}{ll}
 J:&[0,D_{2\lambda}(i+1,j)],\\
 H:&[D_\lambda(i+1,j+1)-D_\lambda(i,j+1),\,D_\lambda(i+1,j+1)].
\end{array}
\]
By \eqref{rect} and \eqref{corner} the second interval starts strictly above the first. This proves the bounds and identifies the last step. Both extrema are attained, by $L_{hf}$ and, for $h>0$, $L_{h-1,f}H$.

Read $h,f$ by Lemma~\ref{inventory} and start with $\lambda=2$. For a final $J$ double $\lambda$ and retain the residual. For a final $H$ replace it by $D_\lambda(h,f)-z_\lambda$. Decrement the corresponding count and repeat. This ends on an axis, where the remaining steps are forced. Thus recovery holds for every starting $\lambda\ge2$. Merging $T,V$ leaves the readings unchanged.
\end{proof}
\head{Sharpness in this family}
The least positive integer coefficient is two. At the same inventory $HHJ$ gives $(s,Z)=(-1,42)$ and $JHH$ gives $(0,41)$. Both give $U_1=41$. At $U_2$ the readings are $40$ and $41$. No optimality among arbitrary weight systems is asserted.

\head{Reading the last step}
For $(h,f)=(3,3)$ at $\lambda=2$, the width is $361$. The $J$ interval ends at $98$ and the $H$ interval starts at $361-131=230$. The ranges below enclose the attainable residuals. The dot marks the observation used in \S6.
\begin{center}
\setlength{\unitlength}{0.95pt}
\begin{picture}(375,54)(-7,-4)
\put(0,17){\color{black!40}\line(1,0){361}}
\put(0,16){\color{sea}\rule{93.1pt}{3pt}}
\put(230,16){\color{navy}\rule{124.45pt}{3pt}}
\put(9,17.5){\color{black}\circle*{5}}
\put(0,21){\makebox(98,16){\scriptsize\color{sea}Final $J$}}
\put(230,21){\makebox(131,16){\scriptsize\color{navy}Final $H$}}
\put(0,1){\makebox(0,10){\scriptsize $0$}}
\put(98,1){\makebox(0,10){\scriptsize $98$}}
\put(230,1){\makebox(0,10){\scriptsize $230$}}
\put(361,1){\makebox(0,10){\scriptsize $361$}}
\end{picture}
\end{center}

\page{What the separate readings lose}
An example of the full procedure is $(89,86,5851)$. The length is $F_{11}$, so $c=9$. The second reading equals $\sigma(p_{12})$, giving $h=3$ and $f=3$. The reference value is $U_2(HHHJJJ)=5842$. The residual starts at nine. In the interior the threshold is the largest residual for a final $J$, namely $D_{2\lambda}(h,f-1)$. Equality goes to $J$.
\[
\begin{array}{ccccccc}
\toprule
 h&f&\lambda&z_\lambda&D_\lambda(h,f)&\text{threshold}&\text{last step}\\\midrule
 3&3&2&9&361&98&J\\
 3&2&4&9&98&17&J\\
 3&1&8&9&17&0&H\\
 2&1&8&8&8&0&H\\
 1&1&8&0&1&0&J\\
 1&0&16&0&0&\text{--}&H\\\bottomrule
\end{array}
\]
Using \eqref{recursive} gives the final steps in reverse order as $J,J,H,H,J,H$, hence the history $HJHHJJ$.

\begin{proposition}\label{score}
At fixed $(h,f)$ the only collisions of $s$ for different histories are
\[
 HJv,\quad JHv
\]
with the same continuation $v$. On such a pair $S$ also agrees and the two values of $Z$ have opposite parity.
\end{proposition}
\begin{proof}
Repeat the residual argument with $s$ alone. The width at $(i+1,j+1)$ is $r_{ij}=2D^s(i+1,j)+b_{ij}$, where $D^s$ is zero on the axes and $D^s(i+1,j+1)=r_{ij}$. Lemma~\ref{gap} gives $b_{ij}>D^s(i,j+1)$ except at $(i,j)=(0,0)$, where both sides are zero. Thus the same induction gives the bounds, and strict separation except at counts $(1,1)$. A common final step can be removed from an equality by Lemma~\ref{moves}. At $(1,1)$ the swap table gives $\Delta S=0$ and $\Delta Z=1$. A common continuation preserves the former and changes only the sign of the latter.
\end{proof}

\head{Computing the reference value}
The decoder needs only the two substitution tables and the three observations. It can compute the reference value without expanding the word. For completeness, for a substitution $g$ with incidence matrix $C_g$ and parent inventory $n$, \eqref{lift} gives
\[
 n'=C_g n,\qquad
 N'=C_g N C_g^{\mathsf T}+\sum_x n_x N(g(x)).
\]
Start with the single $A$ and a zero table. Following $L_{hf}$ gives the reference value. For the other entries one may compute $B^i(1+B)^j n(A)$ and the two row sums by recurrence on $0\le i\le h$, $0\le j\le f$. Each cell uses a bounded number of integer operations. After tabulation there is one decoding step per round. The integer sizes grow with the history.

\page{A criterion for other binary histories}\label{general}
The residual method also gives a sufficient condition that involves no alphabet, incidence matrix or spelling convention. It can be tested whenever a score of a morphic output has a simple transformation law on equal-count histories.

\begin{proposition}\label{criterion}
Let $s$ be any integer score of binary histories. Suppose that differences between equal-count histories scale by $-1$ under a common final $H$ and by $2$ under a common final $J$. Suppose also that
\[
 s(vJH)-s(vHJ)=b_{ij}\ge0
\]
depends only on the counts $(i,j)$ of $v$. Set $r_{ij}=\sum_{l=0}^j 2^{j-l}b_{il}$. Assume
\[
 b_{0j}>0\quad(j>0),\qquad b_{i+1,j}>r_{ij}\quad(i,j\ge0).
\]
Then the counts and the score determine a list of at most two candidates containing the true history. Any tie between distinct histories exchanges their initial $HJ$ and $JH$ and leaves the remaining steps unchanged.
\end{proposition}
\begin{proof}
Let $D(h,f)$ be zero on the axes and $D(i+1,j+1)=r_{ij}$. With $z(t)=s(t)-s(L_{hf})$, moving the last hidden step as in \S\ref{dec} gives
\[
 z(tH)=D(h+1,f)-z(t),\qquad z(tJ)=2z(t).
\]
At $(i+1,j+1)$ the two residual intervals have endpoints
\[
 [0,2D(i+1,j)],\qquad
 [D(i+1,j+1)-D(i,j+1),D(i+1,j+1)] .
\]
Indeed the axis bounds are immediate, and at each induction step the distance from the first upper endpoint to the second lower endpoint is $b_{ij}-D(i,j+1)$. It is nonnegative and is positive except possibly at $(0,0)$. Thus both intervals are inside the asserted range. Strip the forced last choice by halving or reflecting the residual. At $(1,1)$ list both prefixes if necessary. Every removed step is common to both candidates.
\end{proof}

\head{Why whole outputs matter}
Even within a single reachable word, distinct factors can share every ordered pair count. In $W(HHJJHJHH)$, of length $233$, the length-seven factors at offsets $122$ and $155$ (starting at zero) are
\[
 MDAMDAM,\qquad DAMMMDA .
\]
With $X=DA$ these are $MXMXM$ and $XMMMX$. Both have three $M$'s, two $X$'s, and three occurrences each of $MX$ and $XM$ as scattered pairs. Expanding $X$ preserves the equality by \eqref{lift}. This also rules out deducing Theorem~\ref{main} by embedding every output in a word whose distinct equal-length factors are separated by scattered pairs.

\page{Deleting Mem}
Let $\rho$ delete $M$, and let $\mu$ replace $V$ by $T$. For the next result one may use either $\rho$ or $\mu\rho$.
\begin{theorem}\label{erase}
Two distinct histories give the same erased word exactly when they are
\[
 HHJv,\quad HJHv
\]
in either order. At cost $c\ge4$ the number of distinct erased words is the Lucas number $L_{c-1}$, where $L_0=2,L_1=1$ and $L_{n+2}=L_{n+1}+L_n$. The erased word and one bit of the original initial run of $M$'s determine the history.
\end{theorem}
\begin{proof}
The words $MMDLTALP$ and $MDMLTALP$ from $HHJ,HJH$ agree after deletion. Further steps preserve this equality since $M$ produces only $M$'s. For necessity use the coarser view $\mu\rho$. The projected images on $A,L,P,D,T$ are
\[
\begin{array}{c@{\qquad}ccccc}
 H & LP & D  & A  & LT  & AT\\
 J & ALP& LD & PA & DLT & TAT
\end{array}
\]
Deletion and merging commute with these projected rules. The first row is a suffix code and the second a prefix code. Cancel common final operations. Equality with the empty history is impossible since the projected $H$ does not shorten words, the projected $J$ strictly increases length, and both first steps give length at least two.

Suppose now that $W(xH)$ and $W(yJ)$ have equal projections. In a projected $H$-output, $P$ must follow $L$, $T$ must follow $A$ or $L$, and every $L$ must be followed by $P$ or $T$. Scanning the second row, $ALP$ and $DLT$ pass these tests and leave a neutral last letter. $LD$, $PA$ and $TAT$ cannot be the next block. Thus the projected predecessor of $yJ$ uses only $A,D$. A $T$ appears by round three and persists. Indeed both rules send $D$ and $T$ to words containing $T$, and each two-round word contains $D$. The projected words through two rounds are
\[
\begin{array}{c@{\quad}ccccccc}
 &\varepsilon&H&J&HH&HJ&JH&JJ\\
 &A&LP&ALP&DA&LDPA&LPDA&ALPLDPA
\end{array}
\]
Only $y=\varepsilon,HH$ remain. Parsing their $J$-images from the right with the $H$ code requires respectively $PA,LDPA$ as the projected word of $x$. Neither contains $T$, so the same list leaves just $x=HJ,y=HH$.

Histories of cost $c$ are compositions into ones and twos, hence number $F_{c+1}$. Deleting the representatives beginning $HJH$ removes $F_{c-3}$ for $c\ge4$. The difference is $L_{c-1}$ by the Fibonacci recurrence.

Finally, the exceptional initial words begin $M(MD)$ and $MD$. The common block $MD$ retains a non-$M$ letter under either map. The extra leading $M$ becomes $2^{f-1}$ copies, where $f$ is the total number of full steps. Thus bit $f-1$ of the initial run length flips, counting from bit zero. Lemma~\ref{inventory} gives $f$ from the erased inventory. For $f=0$ the bit is immaterial. A collision already occurs at cost four, so zero bits cannot suffice.
\end{proof}

\page{Contiguous counts can agree for exponentially long windows}
Here a factor is contiguous, and its count includes overlapping occurrences. Equality for every factor through length $k$ is $k$-abelian equivalence \cite{ksz}.
\begin{theorem}\label{local}
For each $r\ge0$ put $q=2^r$. The two histories
\[
 HJH^3J^r,\qquad JHH^3J^r
\]
give words with identical factor counts through length $q+1$. At length $q+2$, the first word has exactly one more occurrence of $VM^{q+1}$.
\end{theorem}
\begin{proof}
Start from $L\,MD\,P\,A$ and $L\,P\,MD\,A$. The images of the four indicated blocks under $H^3$ are
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\toprule
 \text{block}& H^3\text{ image}&\text{notation after applying }J^r\\\midrule
 L&MMDAV&U\\
 MD&MMLTLPAV&X\\
 P&MDA&Y\\
 A&MLTLP&W\\\bottomrule
\end{array}
\]
We compare $UXYW$ with $UYXW$. Each block begins with $M^q$ and has length at least $q+1$, since $J(M)=MM$ and $J(x)$ begins with $x$. For any pattern of length at most $q+1$, occurrences starting in a block other than the last are determined by that block followed by $M^q$. Each such block occurs once in each ordering, and the last block is fixed.

At length $q+2$ a difference can only arise from the last position of a block, where the next $q+1$ letters matter. After the common $M^q$ prefix, $X,Y,W$ have next letters $M,D,L$, respectively. Blocks $U,X$ end in $V$, while $Y$ ends in $A$ or $P$, since the last letters of $J(A),J(P)$ alternate. Thus the boundary $U|X$ gives the extra occurrence, and no other changed boundary contributes.
\end{proof}

\head{Two distinct meanings of order}
The histories have $r+5$ rounds. Even retaining every factor count up to length $2^r+1$ loses their order, while the statistics in Theorem~\ref{main} need only two positions at a time. The distance between the two positions is unrestricted. For $r=0$ the two words already agree on all letters and adjacent pairs and differ on $VMM$.

\head{A remaining question}
The coefficient of each entry of $N$ in $U_{2,c}$ is explicit once the length is known. Is there one fixed integer matrix $K$, independent of length, such that the inventory and $\sum_{x,y}K_{xy}N_{xy}$ determine the history? Theorem~\ref{main} does not answer this question.

\page{Scope and related work}
\head{The origin of the rules}
This question arose from \emph{milui}, the spelling out of Hebrew letter names. The Fibonacci behaviour of repeated full spelling was discussed in 2016 \cite{alex}. A later exposition credits R.~Yitzchak Ginsburgh and discusses both full and inner expansions \cite{alpha}. Pure iterations of $J$ and $H$ here have lengths $F_{2f+2}$ and $F_{h+2}$. We take those phenomena as motivation. Arbitrarily switching the rule for the entire word is a mathematical experiment. No traditional prescription for such switching is assumed.

\head{Counting scattered subwords}
In the terminology of Rigo and Salimov \cite{rs}, equality of single-letter and scattered pair counts is 2-binomial equivalence. They proved separation of equal-length Sturmian factors. Lejeune, Rigo and Rosenfeld \cite{lrr} proved the analogous property for the Tribonacci word. Vivion \cite{vivion} obtained four further families. The factor example in \S\ref{general} distinguishes separation on this orbit from separation throughout a factor language. The lift of a morphism to scattered counts is established machinery \cite{lrr,rsw}. Our use of it is to identify a scalar transformation law, then prove a strict inequality between consecutive rows.

\head{Reconstruction and recognizability}
Richomme and Rosenfeld \cite{rr} study word reconstruction from subword or factor queries. Golafshan, Huch and Rigo \cite{grh} treat regular languages of polynomial growth. The present orbit is nonregular. Its unary length image has unbounded gaps between consecutive Fibonacci lengths, which is impossible for an infinite unary regular language because the state sequence of an automaton on one letter is eventually periodic. Recognizability for a sequence of morphisms \cite{bsty} addresses decomposition under prescribed rules. Here the order of the rules is itself the unknown, and the observation discards the locations of the pairs.

\head{Formal verification}
The Lean~4.24.0 development uses \texttt{Std}. Lists of operations are stored latest first. In namespace \texttt{Aleph.Grid}, \texttt{recovery} and \texttt{recovery\_merged} invert the triple. Theorems \texttt{Table.recover\_full} and \texttt{Table.recover\_merged} start from literal ordered-pair counts. The latter pads the missing symbol with a zero row and column. For the computable repair bit see \texttt{Aleph.explicit\_repair}. The key inequalities are \texttt{short\_gap} and \texttt{ordered}. In namespace \texttt{Aleph}, \texttt{Certificate.invert\_correct} gives the general candidate decoder. The erasure results are \texttt{erased\_merged\_iff}, \texttt{lucas\_count} and \texttt{repaired\_injective}. The contiguous statement is \texttt{contiguous\_gap}. The proof covers the inverse on valid data. The optimised implementation, worked example, computational costs, language comparison above and historical remarks are outside the formalisation. Sources and replay instructions are available from the author.

\page{Acknowledgements and provenance}
My study of \emph{milui} in Kabbalah led me to ask what a word remembers about the way it was formed. I am grateful to the late Amos J.~Wittenberg, of blessed memory, for our work together on the Fibonacci pattern in the expansion of Aleph in 2024. I hope this work may, in some small measure, help to reveal the unity of Hashem (\emph{Yichud Hashem}).

\head{Use of AI}
Eli Katz directed the investigation. OpenAI models developed the mathematics, proofs, Lean formalisation, software and manuscript and assisted with literature searches. Claude (Anthropic) reviewed an earlier draft and independently checked finite cases of that version. The single weighted pair reading and its proof were developed subsequently. This preprint has not been peer reviewed.

\begingroup
\fontsize{10.95pt}{13.6pt}\selectfont

\endgroup

\begin{thebibliography}{12}\raggedright
\setlength{\itemsep}{6pt}\setlength{\parskip}{0pt}
\bibitem{alex} G.~Aleksandrowicz.
\href{https://gadial.net/2016/04/28/fibonacci_in_alphabet/}{Is the Fibonacci sequence hidden in the Hebrew alphabet?}
\emph{Lo Meduyak}, 28 April 2016. In Hebrew, title translated.
\bibitem{bsty} V.~Berth\'e, W.~Steiner, J.~Thuswaldner and R.~Yassawi.
\lnk{10.1017/etds.2017.144}{Recognizability for sequences of morphisms}.
\emph{Ergodic Theory and Dynamical Systems} \textbf{39} (2019), 2896--2931.
\bibitem{grh} M.~Golafshan, A.~Huch and M.~Rigo.
\lnk{10.1016/j.dam.2026.02.024}{A word reconstruction problem for polynomial regular languages}.
\emph{Discrete Applied Mathematics} \textbf{385} (2026), 280--296.
\bibitem{ksz} J.~Karhum\"aki, A.~Saarela and L.~Q.~Zamboni.
\href{https://arxiv.org/abs/1301.5104}{On a generalization of Abelian equivalence and complexity of infinite words}.
\emph{Journal of Combinatorial Theory, Series A} \textbf{120} (2013), 2189--2206.
\bibitem{lrr} M.~Lejeune, M.~Rigo and M.~Rosenfeld.
\lnk{10.1016/j.aam.2019.101947}{Templates for the $k$-binomial complexity of the Tribonacci word}.
\emph{Advances in Applied Mathematics} \textbf{112} (2020), 101947.
\bibitem{rr} G.~Richomme and M.~Rosenfeld.
\href{https://arxiv.org/abs/2301.01571}{Reconstructing words using queries on subwords or factors}.
arXiv:2301.01571 (2023).
\bibitem{rs} M.~Rigo and P.~Salimov.
\lnk{10.1016/j.tcs.2015.07.025}{Another generalization of abelian equivalence: binomial complexity of infinite words}.
\emph{Theoretical Computer Science} \textbf{601} (2015), 47--57.
\bibitem{rsw} M.~Rigo, M.~Stipulanti and M.~A.~Whiteland.
\lnk{10.1016/j.ejc.2024.103932}{Characterizations of families of morphisms and words via binomial complexities}.
\emph{European Journal of Combinatorics} (2024), 103932.
\bibitem{alpha} The First Verse.
\href{https://www.thefirstverse.com/en/blog/the-alpha-sequence}{A 3,000-Year-Old Pattern Hidden in the Hebrew Alphabet}.
13 April 2026, especially the section on three independent proofs. Expository account.
\bibitem{vivion} L.~Vivion.
\lnk{10.1016/j.tcs.2026.115792}{New examples of words for which binomial complexities and subword complexity coincide}.
\emph{Theoretical Computer Science} \textbf{1070} (2026), 115792.
\end{thebibliography}
\end{document}